\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,graphicx,booktabs,microtype}
\usepackage[margin=25mm,top=23mm,bottom=24mm]{geometry}
\usepackage{xcolor}
\definecolor{ink}{HTML}{174D6B}
\usepackage[colorlinks=true,allcolors=ink]{hyperref}
\usepackage[font=small,labelfont={bf,color=ink},margin=6pt]{caption}
\newcommand{\ket}[1]{\lvert#1\rangle}
\newcommand{\bra}[1]{\langle#1\rvert}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\E}{\mathbb E}
\newcommand{\Pe}{P_{\mathrm e}}
\newcommand{\dd}{\mathrm d}
\newcommand{\hh}{\mathcal H}
\newcommand{\J}{\mathcal J}
\newcommand{\CatTitle}{Reading a cat-state phase with a parity rotation before a lossy link}
\hypersetup{pdftitle={\CatTitle},pdfauthor={Rongzhen Dai}}
\begin{document}
\begin{center}
{\LARGE\bfseries \CatTitle\par}
\vspace{9pt}
{\large Rongzhen Dai\par}
\small Independent Researcher, Yangzhou, Jiangsu 225000, China\\
\href{mailto:dairongzhen3@gmail.com}{dairongzhen3@gmail.com}
\end{center}
\begin{abstract}
We ask where to place a rotation that treats even and odd photon numbers differently when reading the relative phase of thermally broadened cat states across a lossy link. One of two equally likely phase factors, $+i$ or $-i$, is chosen once and kept fixed across independent preparations. At the thermal-noise threshold where the Wigner phase-space function becomes nonnegative, moving loss downstream of the rotation strictly lowers the large-amplitude growth exponent of the preparation count for rotation followed by field-quadrature (homodyne) measurement. At coherent amplitude 2, mean bath occupation 5 and 80\% energy transmission through the additional link, rotating before the link and recording the signs of small quadrature outcomes brings the error below 5\% in 10,911 preparations. The specified adaptive receivers after the link need at least 13,347 preparations, even when they choose on each copy between rotation followed by homodyne detection and displaced parity. Displaced parity alone, which shifts the field and records even or odd photon number, requires at least 22,938 preparations. These counts include every prepared copy. A damped Kerr-pulse model quantifies how loss during the rotation affects the error at fixed combined transmission through the pulse and the additional link.
\end{abstract}

\section{Which end of the link should perform the rotation?}

Consider a source that repeatedly prepares one of two states,
\begin{equation}
 \ket{\psi_\sigma}=\frac{\ket{\alpha}+i\sigma\ket{-\alpha}}{\sqrt{2}},
 \qquad \alpha>0,\qquad \sigma\in\{+1,-1\}.
 \label{eq:cats}
\end{equation}
The receiver knows the phase reference and $\alpha$. The sign $\sigma$ is drawn once with equal probabilities and remains fixed for $N$ independent preparations. A possible use is to diagnose a reversed phase setting in a preparation sequence. If the sign varies between preparations, pooling outcomes no longer identifies one fixed phase setting.

Optical atom--cavity experiments have resolved these relative phases by conditioned homodyne tomography \cite{hacker}. They also occur in the microwave preparation of travelling cat states \cite{bao}. Hegels et al.\ report separate homodyne histograms for two circular polarizations of a control photon and a combined equivalent detection loss of 21\% \cite{hegels}. This puts a loss of order one fifth on a relevant scale. We use a pure-loss link with a specified energy transmission after a thermal channel. Separating these two stages lets us move a controlled amount of attenuation across the receiver while holding the input state fixed.

Distinguishability under loss has been studied for the even and odd superpositions, including the effect of a squeezed environment on quantum relative entropy \cite{gabris}. Photon-count parity statistics for attenuated even and odd cat states have also been derived \cite{gon}. The two states in Eq.~\eqref{eq:cats} instead have identical photon-number distributions. Their label resides in the relative phase, rather than the photon-number probabilities. Br\"auer et al.\ introduced a measurable criterion for cat-like interference structure (catability) \cite{brauer}; Matul\'{i}k et al.\ extended it to these same $\pm i$ states using displaced parity (photon-number parity at a shifted phase-space point), including tests under optical loss \cite{matulik}. Their criterion characterizes the prepared state. We instead compare the number of independent preparations required to decide a fixed unknown sign when a phase operation can be placed on either side of a specified lossy link. Optimal Gaussian strategies for binary coherent signals and for particular families of Gaussian states \cite{takeoka,roberson} concern different inputs. Here the task is to read a sign from thermally broadened superpositions at a fixed error probability.

Nonlinear optical transformations followed by homodyne detection have long been considered for discrimination of coherent signals \cite{sasaki95,moran}. Kerr operations and coarse homodyne detection have also been proposed for Bell tests with coherent-state superpositions \cite{stobinska}; photon-number-selective gates offer another means of setting number-dependent phases \cite{heeres}. In a related sensing problem, antisqueezed cats improve resistance to losses when detecting an imposed phase shift \cite{gorshenin}.

Adaptive strategies for reducing average copy consumption \cite{tian} address a different resource from a prescribed number of copies. We compare the order of the same parity-dependent phase operation and the same loss for two thermally broadened relative-phase states. The far-end receiver may use its entire continuous record and choose new settings after each shot. The question is whether a fixed early operation can reach a prescribed decision error with fewer preparations than any such late operation.

\section{A finite-copy separation}
\label{sec:finite}

Let $\hat n=a^\dagger a$ count photons and let $\Pi=(-1)^{\hat n}$ be the photon-number parity (positive for even numbers, negative for odd numbers). Each copy first passes through a thermal attenuator of energy transmission $\eta$ and mean bath occupation $\bar n>0$. We choose
\begin{equation}
 \eta=\frac{2\bar n+1}{2\bar n+2},\qquad
 D=1+2\bar n(1-\eta)=2\eta.
 \label{eq:threshold}
\end{equation}
Here $D$ is the quadrature variance of either displaced thermal component, in units of the vacuum variance. At this transmission the Wigner function is nonnegative and touches zero; higher transmission produces negative fringes (Supplement, Sec.~S1). This boundary tests whether early phase conversion can help even after thermal noise has erased Wigner negativity. We then apply, in order,
\begin{equation}
 \text{vacuum loss } \tau
 \quad\longrightarrow\quad V_\chi=e^{-i\chi\Pi}
 \quad\longrightarrow\quad\text{vacuum loss }g
 \quad\longrightarrow\quad X_\theta=ae^{-i\theta}+a^\dagger e^{i\theta}.
 \label{eq:sequence}
\end{equation}
Here $\tau$ and $g$ are energy transmissions with product $\gamma$. The rotation angle $\chi$ controls the relative phase of even and odd photon numbers; the local oscillator phase $\theta$ selects the field quadrature relative to the known phase reference. The vacuum variance is one. An adaptive receiver may use the entire preceding record and private randomness to choose both angles on each fresh copy. It makes one homodyne measurement per copy. The comparison holds the number of input copies and the energy transmission fixed. Gate time and preparation rate enter separately.

\paragraph{An attainable rule.}
Set $\chi=\pi/4$ and $\theta=0$. Count a vote $+1$ when $0<X_0\leq 2.4$ and $-1$ when $-2.4\leq X_0<0$. Every other reading counts as zero. Choose the sign of the total and break ties with a fair coin. The width 2.4 is a fixed design choice for this finite test. We use the same width on both sides of the link.

\paragraph{Result.}
For $\alpha=2$, $\bar n=5$ and $\gamma=0.80$, the smallest $N$ meeting $\Pe\leq 0.05$ with this rule is 10,911 if the rotation comes first, and 28,341 if the link comes first. In the latter order, \emph{every} adaptive receiver in Eq.~\eqref{eq:sequence} has $\Pe>0.05$ through $N=13{,}346$. The source can therefore apply a fixed rotation, leaving only a running count at the destination.

\begin{table}[!htb]
\centering\small
\caption{Equal-prior error for $N=12{,}000$, $\alpha=2$, $\bar n=5$ and $\gamma=0.80$. The first two rows give computed risks. Each remaining row bounds the best possible decision from the specified continuous record. The final column gives the corresponding exact count or necessary lower bound at 5\%.}
\label{tab:main}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}llrr@{}}
\toprule
Rotation & Readout & Error (\%) & Copies at 5\%\\ \midrule
Before loss & Fixed window & 4.226 & 10,911\\
After loss & Fixed window & 14.224 & 28,341\\ \midrule
After loss, $\chi=\pi/4$ & Adaptive $\theta$ & $\geq 6.353$ & $\geq 13{,}883$\\
After loss & Adaptive $\chi,\theta$ & $\geq 5.973$ & $\geq 13{,}347$\\
None & Adaptive $\theta$ & $\geq 13.349$ & $\geq 25{,}858$\\
\bottomrule
\end{tabular*}
\end{table}

\section{Why small quadrature readings carry the sign}

Write $\phi_A$ for a centered normal density of variance $A$. For the fixed conversion $V_{\pi/4}$, the two output densities are $F_\theta+\sigma G_\theta$, where
\begin{align}
 F_\theta(x)&=\tfrac12\{\phi_A(x-m\alpha\cos\theta)+\phi_A(x+m\alpha\cos\theta)\},\label{eq:f}\\
 G_\theta(x)&=\frac{r}{2d}\{\phi_B(x-v\alpha\cos\theta)-\phi_B(x+v\alpha\cos\theta)\},\label{eq:g}\\
 d&=1+\tau(D-1),\quad A=1+g(d-1),\quad B=1-g+g/d,\nonumber\\
 m&=\sqrt{2\gamma D},\quad v=m/d,\qquad r=\exp[-(2-\tau D/d)\alpha^2].\nonumber
\end{align}
The rotation leaves the even part $F_\theta$ invariant. It maps the interference term into a difference of narrower distributions. The rotated interference term contains displaced copies of the product $T_d\Pi$, where $T_d$ is a thermal density operator of quadrature variance $d$. The quadrature density of this signed product is Gaussian with variance parameter $1/d$ and integral $1/d$ (Sec.~S1). For $\cos\theta\neq 0$ the two Gaussian centers in the signed term lie closer to zero than their counterparts in the common density. At $\theta=\pi/2$ the rotated signal vanishes. At fixed $\gamma$, interchanging the two loss stages leaves $m$ and $A$ unchanged. It changes the attenuation, displacement and width of the odd component together.

\begin{figure}[!htb]\centering\includegraphics[width=.95\linewidth]{profile.pdf}\caption{The same histogram of magnitudes can conceal different amounts of phase information ($\alpha=2$, $\bar n=5$, $\gamma=0.80$). (a) The density of $|X_0|$ is $2F_0$ in both orders. (b) With equal priors the local excess probability of one label over the other is $|G_0/F_0|$. Shading marks the interval that contributes votes in Table~\ref{tab:main}.}\label{fig:profile}\end{figure}

For width $U$, put $s=2\int_0^U F_0(x)\,\dd x$ and $c=2\int_0^U G_0(x)\,\dd x$. The probabilities of positive, negative and zero votes are $(s+\sigma c)/2$, $(s-\sigma c)/2$ and $1-s$. The log likelihood ratio is proportional to the sum of votes. For $U=2.4$ both orders have $s=0.213517$. Placing the rotation first increases $c$ from 0.004515 to 0.007275. The large readings contribute many nearly unbiased votes if one counts every sign. Doing so raises the error in the first row of Table~\ref{tab:main} from 4.23\% to 14.15\%. Section~S2 evaluates the finite distribution and includes zero votes in the budget.

\subsection{What can be recovered by changing both angles?}

For any setting let $F$ be the common density and $G$ the signed half-difference. A measure of the single-readout contrast is $\J$ (half the triangular discrimination), which weights squared relative contrast by the common probability density. We also use the Hellinger affinity $\hh$, the overlap of the square roots of the two densities. Define
\begin{equation}
 \J=\int G^2/F,\qquad \hh=\int\sqrt{F^2-G^2}.
\end{equation}
For the fixed conversion and $\theta=0$, numerical integration shows that $|X_0|\leq2.4$ contains 92.1\% (rotation first) and 85.5\% (loss first) of $\J$ at the parameters of Table~\ref{tab:main}. If $\J\leq j$ and $|G/F|\leq u<1$ uniformly in the settings, then $\hh\geq h=1-j/(1+\sqrt{1-u^2})$. Conditional affinities multiply as lower bounds, so the affinity of the two complete record distributions is at least $h^N$ even under feedback. The minimum equal-prior error is half of one minus the total variation distance between the record distributions. Bounding this distance by the affinity gives
\begin{equation}
 \Pe\ \geq\ \frac{1-\sqrt{1-h^{2N}}}{2}.
 \label{eq:bound}
\end{equation}

For an arbitrary rotation, $G$ is the sum of the direct interference term multiplied by $\cos(2\chi)$ and Eq.~\eqref{eq:g} multiplied by $\sin(2\chi)$. Their strongest signals occur in different quadratures. Section~S3 bounds $\J$ by a convex function of $\cos^2\theta$. Only its two endpoints are needed. With the link first, $j<0.000124403$ and $u<0.029581$ suffice. Equation~\eqref{eq:bound} gives the fourth row of Table~\ref{tab:main}. This argument covers changes of angle based on all prior analogue values, including values outside the counting interval.

Even removing the extra link entirely leaves direct homodyne detection with an error of at least 7.171\% at 12,000 copies. For these threshold states the quadrature perpendicular to the coherent displacement is as informative for binary decisions as any adaptive sequence of direct homodyne angles. Section~S4 proves this ordering and bounds the resulting likelihood test. Displaced counting and measurements on several copies at once fall outside this homodyne comparison.

\section{How the cost grows with amplitude}

Let $N_\epsilon$ be the minimum number of independent copies for a fixed error target $0<\epsilon<1/2$ within Eq.~\eqref{eq:sequence}. Fix $1<D<2$, $0<\gamma\leq1$ and a split $\tau\in[\gamma,1]$, with $g=\gamma/\tau$. For $\alpha\to\infty$,
\begin{align}
 N_\epsilon &= \Theta\!\left(\exp[E(\tau)\alpha^2]\right), \label{eq:asym}\\
 E(\tau)&=4-\frac{2\tau D}{d}-\frac{(m-v)^2}{2A-B}
 =4-\frac{2D\tau(1+3w)}{(1+2w)d+w},\qquad w=\gamma(D-1).
 \label{eq:expo}
\end{align}
This is a growth rate in the coherent amplitude at fixed target error. It differs from the error exponent at fixed states as the number of observations tends to infinity, as studied in controlled binary hypothesis testing \cite{controlled}. The denominator in the last fraction is affine in $\tau$ with positive intercept $1+3w$. Hence $E$ decreases strictly with $\tau$. For any nonzero extra loss, placing it all after conversion minimizes the large-amplitude copy-count exponent within the receiver class of Eq.~\eqref{eq:sequence}.

The origin of the gain is visible in the integral of $G_0^2/F_0$. On the positive half-line it concentrates near
\begin{equation}
 x_*=\alpha\frac{2Av-Bm}{2A-B},
 \qquad 0<x_*<v\alpha.
 \label{eq:star}
\end{equation}
There the background is already small, yet the difference in Eq.~\eqref{eq:g} remains detectable. Completing the square gives the last subtraction in the first expression for $E$. Using all the $X_0$ values achieves Eq.~\eqref{eq:asym}. Even a three-outcome rule with $U=x_*$ has the same exponent, with an additional factor of order $\alpha$ in the count (Sec.~S5). At $\alpha=2$ the finite window is wider than this asymptotic prescription.

\begin{figure}[!htb]\centering\includegraphics[width=.95\linewidth]{placement.pdf}\caption{Moving the same loss across a parity rotation. (a) The exponent for a full record decreases from 2.068 to 1.775 as more of the link follows the gate. Direct homodyne exponents at $\gamma=0.80$ and 1 are shown for comparison. (b) Computed finite error with $U=2.4$, $\alpha=2$ and $\bar n=5$. Throughout the solid curves $g=0.80/\tau$.}\label{fig:placement}\end{figure}

For the finite test in Fig.~\ref{fig:placement}(b), the 5\% crossing occurs numerically at $\tau\simeq0.9773$. Thus losing even a few percent of the energy upstream matters. The monotonicity proof applies to the exponent. The crossing pertains to one counting rule and one sample size. The finite-copy separation also persists in a neighborhood of the thermal threshold, by continuity of the fixed-rule risk and the uniform late-receiver affinity bound. With $\bar n=5$ fixed, numerical examples on both sides of this threshold are given in Supplement, Sec.~S9.

\section{Other ways to read the same sign}

The resource cost depends on the measurement available to the receiver. An ideal measurement can resolve the two nonzero eigenstates of the Hermitian operator $i(\ket{x}\bra{-x}-\ket{-x}\bra{x})$ and record a third outcome for their orthogonal complement. Choosing $x=\sqrt{\eta}\alpha/(2D-1)$ meets the 5\% target in 5,394 copies without extra loss (Sec.~S6). For comparison the fixed homodyne window after an ideal rotation needs 9,092 copies in the same setting. An apparatus capable of implementing that projection would have a substantial advantage at this amplitude in the absence of link loss. With 20\% loss before the same projection its error rises to 8.20\% at 12,000 copies. The comparison is sensitive to which side of the loss allows coherent control.

A second option uses a displacement followed by photon detection, as in coherent-signal discrimination \cite{wittmann}. We randomize the displacement between $+iy$ and $-iy$, split the light equally between $M$ detectors that report only a click or no click and give opposite weights to zero and one click. The sign of the displacement determines the orientation of the vote. Multiple clicks give zero weight. Table~\ref{tab:options} illustrates how a feasible count depends on the position of the attenuation. In the counting examples the attenuator precedes the displacement. Both settings are specific designs, with unit detector efficiency after the stated loss and no false clicks in the absence of photons (dark counts).

A further comparison addresses displaced parity itself, as used to characterize the $\pm i$ states in Ref.~\cite{matulik}. Suppose all loss precedes the measurement, each fresh copy is displaced by an arbitrary complex amplitude, and one ideal even-or-odd photon-number result is recorded. The displacement may depend on the entire preceding record. For the parameters of Table~\ref{tab:main}, the two conditional binary distributions have affinity greater than $0.9999638$ at every displacement (Supplement, Sec.~S6). The same conditional-affinity argument as in Eq.~\eqref{eq:bound} yields error greater than 11.9\% at 12,000 copies and at least 22,938 copies are necessary at the 5\% target. This bound compares a binary measurement of displaced parity, including biased outcomes, rather than the full catability certification procedure or arbitrary quantum measurements. The 13,347-copy necessary bound also holds if, on each fresh copy after the link, the receiver may choose between the rotation-and-homodyne measurement of Eq.~\eqref{eq:sequence} and this displaced-parity measurement. Each conditional setting in either class obeys the weaker common affinity bound used in Sec.~3.1. The choice of measurement type may depend on previous outcomes; the two operations are not composed on the same copy.

\begin{table}[!htb]\centering\small
\caption{Error probabilities in percent for 12,000 preparations with $\alpha=2$ and $\bar n=5$. All entries are attained by the indicated idealized rules. The projection and the displacement follow all loss. The projection amplitude $x$ is held fixed.}
\label{tab:options}
\begin{tabular*}{.95\linewidth}{@{\extracolsep{\fill}}lrr@{}}
\toprule
Measurement & No extra loss & 20\% extra loss\\\midrule
Two eigenvectors and complement & 0.707 & 8.201\\
Displacement and clicks, $M=3$, $y=0.46$ & 6.462 & 18.834\\
Displacement and clicks, $M=8$, $y=0.44$ & 3.366 & 14.984\\
Rotation before link, $U=2.4$ & 2.940 & 4.226\\
\bottomrule
\end{tabular*}
\end{table}

\paragraph{Quantum-state comparison.}
At the parameters of Table~\ref{tab:main}, the number-basis calculation gives a larger single-copy trace distance for early rotation: 0.014625 versus 0.010687 for late rotation. The trace distance is the largest difference in the probability of a measurement outcome between the two states. The two attenuated states are thus more distinguishable in the early placement in this calculation. For $N=12{,}000$, the estimated quantum Chernoff upper bound for early collective discrimination is 2.78\%, and the estimated root-fidelity (Fuchs--van de Graaf) lower bound for late collective discrimination is 2.99\% (Sec.~S9). These estimates are stable across the tested number-basis cutoffs, with no rigorous bound on the infinite-dimensional truncation error. The rigorous finite-copy separation above applies to the specified single-copy receivers.

\section{Loss during a physical rotation}

A parity phase is a demanding operation on a travelling mode. A cavity with a Kerr interaction gives a concrete timing test. In a frame correcting the linear phase, the evolution at $KT=\pi$ satisfies
\begin{equation}
 e^{i\pi\hat n^2/2}=e^{i\pi/4}V_{\pi/4}.
\end{equation}
Even and odd squares give phases $1$ and $i$, respectively. Photon emission during the pulse changes the subsequent number-dependent phase. We therefore evolve the thermal output with
\begin{equation}
 \dot\rho=\frac{iK}{2}[\hat n^2,\rho]+\kappa\left(a\rho a^\dagger-\tfrac12\{\hat n,\rho\}\right)
 \label{eq:lind}
\end{equation}
over $T=\pi/K$, where $\kappa$ is the energy decay rate. The pulse transmits $z=\exp(-\pi\kappa/K)$ of the energy. To keep the total transmission at 0.80 we follow it by a vacuum attenuator of transmission $0.80/z$, provided $z\geq0.80$.

Kirchmair et al.\ reported $K/(2\pi)=325$ kHz and $\kappa/(2\pi)=10$ kHz in a microwave cavity \cite{kirchmair}. These rates set $T=1.54~\mu$s and $z=0.908$. With the input of Table~\ref{tab:main}, Eq.~\eqref{eq:lind} predicts 9.72\% error for the window even with no further loss, and 10.01\% at total transmission 0.80, compared with 16.04\% when the same damped pulse follows the remaining loss. These are calculations for a hypothetical input using published rates. The experiment measured collapse and revival. In this model the thermal input noise is upstream, while the conversion couples to an effectively cold reservoir.

\begin{figure}[!htb]\centering\includegraphics[width=.95\linewidth]{pulse.pdf}\caption{Calculated performance during a Kerr pulse for $\alpha=2$, $\bar n=5$, $U=2.4$ and 12,000 copies. (a) Markers give number-basis calculations, with lines joining sampled ratios on a logarithmic axis. (b) At nominal $K/\kappa=400$ and total transmission 0.80, the pulse duration and damping are held fixed while the actual Kerr strength varies. The dotted line is the 5\% error target.}\label{fig:pulse}\end{figure}

At $K/\kappa=32.5$, a numerical search over window widths at the same quadrature gives errors of 9.22\% (early, $U\simeq2.78$) and 14.55\% (late, $U\simeq2.89$). A normal approximation to the full fixed-angle log-likelihood sum gives 7.42\% and 12.49\%, respectively (Sec.~S9). Thus the original window is not optimal under pulse damping. Neither calculation optimizes all possible measurements.

For the same total transmission, the sampled ratios $K/\kappa=250$ and 300 give 5.05\% and 4.92\%, respectively. At 400 the error is 4.75\%. Errors of $\pm1\%$ in the Kerr strength at fixed pulse time still meet the target in this model, whereas both signs of a 1.5\% error miss it. Keeping the same lossy pulse and moving the remaining attenuation upstream raises the error at 400 from 4.75\% to 14.49\% (Sec.~S8). These comparisons assume a known reference frame, vacuum damping during conversion and an ideal final homodyne measurement. Extra costs of mode capture, release and preparation must be measured separately.

\section{A test with labeled preparations}

A calibration run can interleave preparations with known signs. For the instantaneous rotation in Eq.~\eqref{eq:sequence} at $\gamma=0.80$, both signs and both placements give the same fraction $s=0.21352$ of readings in the window. With damping during conversion this prediction changes. For example, at $K/\kappa=32.5$ with the remaining attenuation downstream, $s$ rises to 0.31643.

Multiply each vote by its known sign. For the ideal comparison the mean of this quantity differs by 0.00276 between placements. With 12,000 independent calibration shots per placement the standard error of the difference is 0.00596. Resolving this small difference to two standard errors takes about 224,000 shots per placement (Sec.~S7). Identifying an unknown sign and verifying the size of the advantage have very different experimental costs.

To test accuracy directly, freeze the threshold and phase convention, prepare blocks with one randomly chosen sign per block, conceal it during inference and score the block decisions against the preparation log. Each block of 12,000 preparations supplies one binary test. Calibration copies and repeated test blocks cost additional time. At a successful preparation rate $f$ the acquisition time for a single block is $12{,}000/f$, before any reset or control time excluded from $f$. Conditional preparation rates should include the probability of obtaining the requested label. For the ideal comparison, early conversion is guaranteed to use less acquisition time if its time per copy is below $13{,}347/10{,}911\simeq1.223$ times that of the late receiver, with equal setup costs.

The model gives further checks on calibration. A fixed local-oscillator offset of $15^\circ$ gives 4.75\% error for the early rotation and $20^\circ$ gives 5.18\%. Scaling the off-diagonal coherence terms of the input density operator by 0.96 gives 4.89\%, while 0.95 gives 5.06\%. These are one-at-a-time changes (Sec.~S7). A run with sign-dependent selection or correlated phase drift needs a model for those effects. Keeping $\alpha=2$, $\bar n=5$, $N=12{,}000$ and $U=2.4$, changing only the extra vacuum loss to 21\% (the equivalent-loss scale quoted in Ref.~\cite{hegels}) gives errors of 4.32\% and 14.96\%. The reported histograms describe preparation and detection with different operations. Testing the predicted errors would require labeled blocks under both placements.

\section{Conclusion}

At the Wigner nonnegativity threshold, moving attenuation downstream of a parity rotation strictly lowers the large-amplitude growth exponent of the preparation count for rotation followed by homodyne detection when $1<D<2$ and $0<\gamma<1$. The rotation makes the relative phase visible in the quadrature outcomes between the two large peaks, where the fixed-window readout samples it. At the threshold benchmark $\alpha=2$, $\bar n=5$ and 80\% energy transmission through the additional link, the early fixed-window rule brings the error below 5\% in 10,911 preparations. The specified adaptive late receivers require at least 13,347, including when they choose between rotation-and-homodyne and displaced parity on each copy. Displaced parity alone requires at least 22,938. At that operating point, the number-basis calculation also gives a larger trace distance for the two transmitted states with early rotation. The damped Kerr model quantifies how damping during the rotation competes with the readout advantage of placing the rotation upstream.

The Supplemental Material \cite{sm} provides the derivations and additional numerical controls, including the statistical and quantum-discrimination bounds \cite{be,fvdg,qcb} used in those controls.

\section*{Data and code availability}
The calculations use the states and channels specified here. The reproduction archive at \url{https://doi.org/10.5281/zenodo.25227761} contains the scripts and numerical outputs for the tables, checks and figures. The only experimental inputs are published parameter values.

\section*{Statements and Declarations}
\textbf{Funding.} The author received no external funding for this work. \textbf{Competing interests.} The author declares no competing interests. \textbf{Author contributions.} Rongzhen Dai directed the study and reviewed the manuscript.

\section*{AI Use Disclosure}
At the author's direction, OpenAI Codex and OpenAI ChatGPT (GPT-6.2) assisted with mathematical exploration, manuscript drafting and language editing, code development, and numerical checks. The author has verified the main conclusions, analytical methods, and computational procedures and takes responsibility for the manuscript and its scientific interpretation.

\clearpage
\begingroup
\section*{Supplementary Material}
\ifcsname c@section\endcsname\setcounter{section}{0}\fi
\ifcsname theHsection\endcsname\renewcommand{\theHsection}{supp.\arabic{section}}\fi
\ifcsname c@subsection\endcsname\setcounter{subsection}{0}\fi
\ifcsname theHsubsection\endcsname\renewcommand{\theHsubsection}{supp.\arabic{subsection}}\fi
\ifcsname c@equation\endcsname\setcounter{equation}{0}\fi
\ifcsname theHequation\endcsname\renewcommand{\theHequation}{supp.\arabic{equation}}\fi
\ifcsname c@figure\endcsname\setcounter{figure}{0}\fi
\ifcsname theHfigure\endcsname\renewcommand{\theHfigure}{supp.\arabic{figure}}\fi
\ifcsname c@table\endcsname\setcounter{table}{0}\fi
\ifcsname theHtable\endcsname\renewcommand{\theHtable}{supp.\arabic{table}}\fi
\ifcsname c@proposition\endcsname\setcounter{proposition}{0}\fi
\ifcsname theHproposition\endcsname\renewcommand{\theHproposition}{supp.\arabic{proposition}}\fi
\ifcsname c@theorem\endcsname\setcounter{theorem}{0}\fi
\ifcsname theHtheorem\endcsname\renewcommand{\theHtheorem}{supp.\arabic{theorem}}\fi
\ifcsname c@lemma\endcsname\setcounter{lemma}{0}\fi
\ifcsname theHlemma\endcsname\renewcommand{\theHlemma}{supp.\arabic{lemma}}\fi
\ifcsname c@corollary\endcsname\setcounter{corollary}{0}\fi
\ifcsname theHcorollary\endcsname\renewcommand{\theHcorollary}{supp.\arabic{corollary}}\fi
\renewcommand{\thesection}{S\arabic{section}}
\renewcommand{\theequation}{S\arabic{equation}}
\renewcommand{\thefigure}{S\arabic{figure}}
\renewcommand{\thetable}{S\arabic{table}}

\begin{center}
{\small\bfseries\color{ink} SUPPLEMENTARY MATERIAL\par}
\vspace{6pt}
{\LARGE\bfseries \CatTitle\par}
\vspace{6pt}
Rongzhen Dai
\end{center}
\noindent Sections S1--S3 derive the two measured densities and the finite-copy comparison. Section S4 treats the stronger direct receiver with the extra attenuator removed. Section S5 gives the large-amplitude proof. Sections S6--S8 specify the alternative measurements, calibration tests and numerical calculations. Section S9 gives additional numerical controls.

\section{Propagation of the two phase labels}

Use $X=a+a^\dagger$, $Y=(a-a^\dagger)/i$ and $X_\theta=X\cos\theta+Y\sin\theta$. Write $W(z)=\exp(za^\dagger-z^*a)$ and $T_d=(1-q)q^{\hat n}$, with $q=(d-1)/(d+1)$. Its Wigner density in $(x,y)$ is $\phi_d(x)\phi_d(y)$, normalized to unit integral. A real displacement by $b$ translates $x$ by $2b$. The cross operator $\ket{\alpha}\bra{-\alpha}$ has Wigner density $\phi_1(x)\phi_1(y)e^{-2i\alpha y}$, as follows by translating the vacuum ket and bra in opposite directions.

A thermal beam splitter of transmission $\eta$ transforms each coordinate by scaling by $\sqrt\eta$ and adding independent Gaussian noise of variance $(1-\eta)(2\bar n+1)$. A second vacuum loss $\tau$ gives net scale $\sqrt{\tau\eta}$ and output vacuum-input variance $d=1+\tau(D-1)$ with $D=1+2\bar n(1-\eta)$. In the Gaussian kernel acting on the cross operator, the conditional mean of the incident $Y$ given $y$ is $\sqrt{\tau\eta}\,y/d$ and the conditional variance is $1-\tau\eta/d$. Integrating the phase factor gives
\begin{equation}
 b=\sqrt{\tau\eta}\,\alpha,\quad
 r=e^{-2\alpha^2(1-\tau\eta/d)},\quad
 C=r\, W(b/d)T_d W(b/d).
\end{equation}
Indeed $W(b/d)=e^{-ibY/d}$, so the two equal-sign displacements give the multiplier $e^{-2iby/d}$. Thus, immediately before the rotation,
\begin{align}
 \rho_\sigma&=\rho_0+\sigma L,\quad L=\tfrac i2(C^\dagger-C),\\
 \rho_0&=\tfrac12\sum_{\ell=\pm1} W(\ell b) T_d W(-\ell b).
\end{align}
The Wigner density divided by $\phi_d(x)\phi_d(y)$ is
\begin{equation}
 e^{-2b^2/d}\cosh(2bx/d)-\sigma r\sin(2by/d).
\end{equation}
For $\tau=1$ it is nonnegative exactly when $2\eta\leq D$, by taking $x=0$ and choosing $y$ at the extremum of the sine. The equality gives the reference value of $\eta$. Section~S9 also considers values on either side of this boundary. At this value, $r=\exp[-(2-\tau D/d)\alpha^2]$. The input photon distribution is independent of $\sigma$, since $|1+i\sigma(-1)^n|^2=2$. Rotation-invariant thermal and vacuum loss likewise give identical number distributions for the two labels.

Parity commutes with $\rho_0$ and anticommutes with $L$. Multiplication of $V_\chi=\cos\chi-i\Pi\sin\chi$ on the two sides of the density operator gives
\begin{equation}
 V_\chi\rho_\sigma V_\chi^\dagger
 =\rho_0+\sigma\{\cos(2\chi)L+\tfrac12\sin(2\chi)(C-C^\dagger)\Pi\}.
\end{equation}
Since $C\Pi=rW(b/d)T_d\Pi W(-b/d)$, the remaining identity is the quadrature density of $T_d\Pi$. In the oscillator expansion the coefficients $(1-q)q^n$ become $(1-q)(-q)^n$. The Gaussian summation for $T_d$ extends to $-q$ by the absolutely convergent Mehler series: for $|z|<1$, $\sum_{n\geq0}z^n|\psi_n(x)|^2=[2\pi(1-z^2)]^{-1/2}\exp[-(1-z)x^2/(2(1+z))]$, where $\psi_n$ is the number-state wavefunction in $X$. Multiplying the series by $1-q$ at $z=-q$ gives a Gaussian with integral $(1-q)/(1+q)=1/d$ and variance parameter $1/d$. This is a quadrature identity for a signed operator.

A final attenuator $g$ scales displacements by $\sqrt g$ and adds variance $1-g$. Write $\gamma=\tau g$, $A=1+\gamma(D-1)$, $B=1-g+g/d$, $m=\sqrt{2\gamma D}$ and $v=m/d$. With $p_{\sigma,\theta,\chi}=F_\theta+\sigma G_{\theta,\chi}$ we get
\begin{align}
 F_\theta(x)&=\tfrac12\sum_{\ell=\pm1}\phi_A(x-\ell m\alpha\cos\theta),\\
 G_{\theta,\chi}&=\cos(2\chi)G_{\rm dir}+\sin(2\chi)G_{\rm rot},\label{eq:mix}\\
 G_{\rm rot}(x)&=\frac{r}{2d}\sum_{\ell=\pm1}\ell\,\phi_B(x-\ell v\alpha\cos\theta).
\end{align}
The direct term follows by applying the same Gaussian convolution with $\tau$ replaced by $\gamma$. Put $z=x/\sqrt A$, $\lambda=m\alpha\cos\theta/\sqrt A$, $\nu=m\alpha\sin\theta/\sqrt A$, and $R_\gamma=\exp[-(2-\gamma D/A)\alpha^2]$. In the variable $z$ the common and direct terms are
\begin{equation}
 \sqrt A\,(F_\theta,G_{\rm dir})(\sqrt A z)
 =\phi_1(z)e^{-\lambda^2/2}
 \big(\cosh(\lambda z),-R_\gamma\sin(\nu z)\big).
 \label{eq:dir}
\end{equation}
A reversal of the phase convention reverses the vote orientation. For instance, if an experimental convention assigns a complex coefficient to $\ket{\alpha}\bra{-\alpha}$, it is the conjugate of the relative ket coefficient. In the symmetric, unit-visibility limit of Eqs.~(6)--(7) of Hegels et al.\ (main text Ref.~[3]), a cross coefficient $e^{i\theta_{\rm lab}}$ gives ket coefficients $-i$ and $+i$ for $\theta_{\rm lab}=\pi/2$ and $3\pi/2$, respectively.

\section{Counting error without a normal approximation}

In a symmetric three-outcome measurement, write $a_-=(s-c)/2$, $a_0=1-s$ and $a_+=(s+c)/2$, with $0<c<s$. These are the probabilities of $-1,0,+1$ for $\sigma=+1$. The other hypothesis interchanges $a_+$ and $a_-$. The log likelihood ratio is the vote sum times $\log(a_+/a_-)$. Define $A_j=[z^j](a_-+a_0 z+a_+z^2)^N$. The equal-prior error including half the ties is
\begin{equation}
 \Pe=\sum_{j=0}^{N-1} A_j+\tfrac12 A_N.
\end{equation}
Logarithmic differentiation of the polynomial gives $A_{-1}=0$, $A_0=a_-^N$ and
\begin{equation}
 (j+1)a_- A_{j+1}=(N-j)a_0 A_j+(2N-j+1)a_+ A_{j-1}.
 \label{eq:rec}
\end{equation}
Only nonnegative terms enter up to $j=N-1$. Independently, the number of nonzero votes has law $\mathrm{Bin}(N,s)$. Given $k$ such votes, the number of positive ones is $\mathrm{Bin}(k,(1+c/s)/2)$. Averaging this second lower tail with half weight for ties gives the same error.

\begin{table}[!htb]\centering\small
\caption{Adjacent trials at the 5\% target for a width of 2.4. All rows use $\alpha=2$, $\bar n=5$. The last two columns give probabilities. Minimum counts follow because the likelihood decision can always ignore an extra observation.}
\begin{tabular*}{.91\linewidth}{@{\extracolsep{\fill}}ccrrr@{}}
\toprule
$\tau$ & $g$ & $N_*$ & $\Pe(N_*-1)$ & $\Pe(N_*)$\\ \midrule
1 & 1 & 9,092 & 0.05000760 & 0.04999827\\
1 & 0.80 & 10,911 & 0.05000454 & 0.04999677\\
0.80 & 1 & 28,341 & 0.05000222 & 0.04999923\\
1 & 0.79 & 11,049 & 0.05000365 & 0.04999597\\
0.79 & 1 & 30,131 & 0.05000149 & 0.04999868\\
\bottomrule
\end{tabular*}
\end{table}

The scripts use interval arithmetic for elementary functions at 65 decimal digits. For the normal distribution function $\Phi(x)$ they integrate the Taylor terms of $e^{-t^2/2}$ of orders 0 through 164 in $t^2/2$ between 0 and $x$. The absolute remainder before division by $\sqrt{2\pi}$ is bounded by $|x|^{331}/(2^{165}165!\,331)$ by Taylor's theorem for the nonpositive exponent $-t^2/2$. Input endpoints are rounded out on a $10^{-40}$ grid. Equation~\eqref{eq:rec} uses 54-digit directed decimal operations, taking the opposite endpoint for the positive divisor. Each final interval for the entries of Table~S1 is narrower than $10^{-30}$.

\section{A bound valid for both adaptive angles}

For $p_\pm=F\pm G$, $\J(G)=\int G^2/F$ and $\hh=\int\sqrt{p_+p_-}$, rationalizing $1-\sqrt{1-t^2}$ gives
\begin{equation}
 \tfrac12\J(G)\leq 1-\hh\leq \frac{\J(G)}{1+\sqrt{1-u^2}},
 \qquad |G|\leq uF,\qquad 0\leq u\leq1 .
\end{equation}
If every conditional measurement has $\hh\geq h>0$, integrate the last observation of the joint affinity first, at a fixed common history. Its contribution is at least $h$. Iterating gives $\hh_N\geq h^N$. Independent setting randomness can be included in that history. Cauchy--Schwarz applied to the difference and sum of the square roots gives total variation at most $\sqrt{1-\hh_N^2}$. Equal-prior Bayes error is half of one minus total variation. This proves the main lower bound. We also use $\Pe\leq\hh_N/2$, from $\min(p_+,p_-)\leq\sqrt{p_+p_-}$ for the joint densities.

Write $t=\cos^2\theta$. Equation~\eqref{eq:dir} gives $|G_{\rm dir}|/F_\theta\leq R_\gamma$. In $\J$ the factor $1/\cosh(\lambda z)$ is at most one, and $\E_{\phi_1}\sin^2(\nu Z)=(1-e^{-2\nu^2})/2$. Thus
\begin{equation}
 \J(G_{\rm dir})\leq C_{\rm dir} e^{-\lambda_{\rm dir}t},\quad C_{\rm dir}=R_\gamma^2/2,\quad \lambda_{\rm dir}=m^2\alpha^2/(2A).
\end{equation}
For the rotated component, pair the Gaussian at each sign with the same sign in the denominator. The inequality $(u_1-u_2)^2/(f_1+f_2)\leq u_1^2/f_1+u_2^2/f_2$ and completion of the square give
\begin{align}
 \int\frac{\phi_B(x-l)^2}{\phi_A(x-k)}\,\dd x
 &=\frac{A}{\sqrt{B(2A-B)}}\exp\!\left[\frac{(k-l)^2}{2A-B}\right],\\
 \J(G_{\rm rot})&\leq P e^{\lambda_{\rm rot}t},\quad
 P=\frac{r^2 A}{d^2\sqrt{B(2A-B)}},\qquad \lambda_{\rm rot}=\frac{(m-v)^2\alpha^2}{2A-B}.
 \label{eq:upper}
\end{align}
The maximum single Gaussian ratio likewise gives
\begin{equation}
 \frac{|G_{\rm rot}|}{F_\theta}\leq U_r=
 \frac{r}{d}\sqrt{A/B}\exp\!\left[\frac{(m-v)^2\alpha^2}{2(A-B)}\right].
\end{equation}
Here $A>B$ because $\bar n>0$ and both transmissions are positive. Cauchy--Schwarz in Eq.~\eqref{eq:mix} bounds the squared contrast by the sum of the squared contrasts. Consequently we may take
\begin{equation}
 j=\max\{P+C_{\rm dir},\ P e^{\lambda_{\rm rot}}+C_{\rm dir} e^{-\lambda_{\rm dir}}\},\qquad u=\min\{1,\sqrt{U_r^2+R_\gamma^2}\}.
 \label{eq:cap}
\end{equation}
Indeed $P e^{\lambda_{\rm rot}t}+C_{\rm dir} e^{-\lambda_{\rm dir}t}$ is convex for $0\leq t\leq1$. Each term is evaluated at the \emph{same} quadrature angle before taking the maximum. Maximizing the two terms separately would weaken the comparison.

For $\tau=0.8$, $g=1$, $\alpha=2$, $D=11/6$, the endpoints in Eq.~\eqref{eq:cap} are $0.000124402931$ and $0.000121502552$ to the precision shown. This gives $h>0.99993778492$. With the rotation fixed at $\pi/4$, just use $j=P e^{\lambda_{\rm rot}}$ and $u=U_r$, giving $h>0.99994018804$. Direct readout gives $h>0.99996788740$. Testing $h^{2N}>4(0.05)(0.95)=0.19$ with unrounded bounds gives the excluded counts in Table~1 of the main text.

\section{The direct receiver without extra loss}

\paragraph{Choice of quadrature.}
For $\gamma=1$ put $K_0=\sqrt2\alpha$ and $R=e^{-\alpha^2}$. In Eq.~\eqref{eq:dir}, the common density defines a symmetric probability measure $\mu_\theta$ on $z$ and $T_\theta=G_{\rm dir}/F_\theta$ is odd. For $b\geq0$,
\begin{align}
 \E_{\mu_\theta}(|T_\theta|-b)_+
 &=e^{-\lambda^2/2}\E_{\phi_1}(R|\sin(\nu Z)|-b\cosh(\lambda Z))_+\nonumber\\
 &\leq\E_{\phi_1}(R|\sin(\nu Z)|-b)_+
 \leq\E_{\phi_1}(R|\sin(K_0 Z)|-b)_+ . \label{eq:order}
\end{align}
To see the last inequality, wrap a centered normal of variance $v$ on the circle of circumference $\pi$. Its density $k_v(x)$ is even and nonincreasing for $0<x<\pi/2$. Indeed, start from normalized densities proportional to $\exp(\Lambda\cos 2x)$ and evolve by $\partial_v k=\tfrac12\partial_x^2 k$. The spatial derivative is initially nonpositive on that interval and remains zero at both endpoints by symmetry. The maximum principle preserves its sign. Taking $\Lambda\to\infty$ gives the wrapped normal for $v>0$. The derivative in $v$ of its mass on $[-a,a]$ is $k'_v(a)\leq0$ for $0<a<\pi/2$. Thus $|\sin(\sqrt v Z)|$ increases in stochastic order with $v$, and $\nu^2\leq K_0^2$. The case $v=0$ follows directly.

For any prior weights $a_1,a_2\geq0$ symmetry gives
\begin{equation}
 \int|a_1p_+-a_2p_-|=\E_{\mu_\theta}
 \max\big\{|a_1-a_2|,(a_1+a_2)|T_\theta|\big\}.
\end{equation}
Equation~\eqref{eq:order} maximizes this distance at $\theta=\pi/2$ for every pair of weights. Replace the last measurement of an adaptive policy by this setting at each history. Once the later settings are fixed, hold their observations fixed and absorb their two likelihoods into the prior weights in the current comparison. Integrating over these later observations proves the same replacement at the current step. Backward induction therefore attains the best direct decision using only the interference quadrature.

\paragraph{Finite error.}
Reflect this quadrature so the positive label has density $\phi_1(z)(1+RS)$ with $S=\sin(K_0 z)$. The log likelihood ratio is $2RY$ for $Y=\operatorname{atanh}(RS)/R$. Put $M=\E_{\phi_1}S^2=(1-e^{-2K_0^2})/2$. Then
\begin{equation}
 0<\E_+Y\leq u_0=\frac{RM}{1-R^2},\quad
 {\rm Var}_+(Y)\geq l^2=M-u_0^2,\quad
 |Y|\leq h_0=\frac{\operatorname{atanh}R}{R}.
\end{equation}
Indeed $|S|\leq|Y|\leq|S|/(1-R^2)$ and symmetry gives $\E_+Y=R\E_{\phi_1}SY$ and $\E_+Y^2=\E_{\phi_1}Y^2$. The third absolute central moment is at most $(h_0+u_0){\rm Var}_+(Y)$. For $\alpha=2$ we have $l>0$ and no ties of positive probability. The Berry--Esseen inequality for independent identically distributed variables with constant 0.4748 \cite{supp-be} gives
\begin{equation}
 \Pe\geq\Phi(-\sqrt N u_0/l)-\frac{0.4748(h_0+u_0)}{l\sqrt N}.
\end{equation}
At $N=12{,}000$ the right side exceeds 0.0717161.

\section{Matching the large-amplitude exponent}

The direct bound in Sec.~S3 has exponent $E_{\rm dir}=4-2\gamma D/A$. At $\theta=\pi/2$ the direct information is exactly $C_{\rm dir}(1-e^{-2m^2\alpha^2/A})$. For the rotated measurement $P e^{\lambda_{\rm rot}}$ has exponent $E$ in the main text. Since $\tau/d\geq\gamma/A$ and $m>v$, we have $E<E_{\rm dir}$. Equation~\eqref{eq:cap} bounds the information for every angle pair by $O(e^{-E\alpha^2})$.

To attain this order set $\chi=\pi/4$ and $\theta=0$. Reflecting the negative half-line and factoring out the positive-displacement Gaussians gives
\begin{equation}
 \frac{\J(G_{\rm rot})}{P e^{\lambda_{\rm rot}}}
 =\E\left[\mathbf 1_{\{Y_*>0\}}
 \frac{(1-e^{-2v\alpha Y_*/B})^2}{1+e^{-2m\alpha Y_*/A}}\right],
 \qquad Y_*\sim\mathcal N\left(t_*\alpha,\frac{AB}{2A-B}\right),
\end{equation}
where $t_*=(2Av-Bm)/(2A-B)$. Since $2A-dB=2-d+3g(d-1)>0$ and $t_*-v=B(v-m)/(2A-B)<0$, we have $0<t_*<v$. Couple $Y_*$ at all amplitudes using the same centered Gaussian. The integrand is bounded by one and tends to one almost surely. Hence $\J\sim P e^{\lambda_{\rm rot}}$. Section~S3 bounds $1-\hh$ by constant multiples of $\J$. Its lower bound on error for arbitrary feedback and its upper bound for the fixed setting give $N_\epsilon=\Theta(e^{E\alpha^2})$. Substituting $A=1+w$, $B=1-w/d$ and $v=m/d$ gives the second expression for $E$ in the main text.

For $U=t_*\alpha$ let $l_s=(m-t_*)^2/(2A)$ and $l_c=2-\tau D/d+(v-t_*)^2/(2B)$. Integrating the normal tails at this endpoint gives
\begin{equation}
 s=\Theta(\alpha^{-1}e^{-l_s\alpha^2}),\qquad
 c=\Theta(\alpha^{-1}e^{-l_c\alpha^2}).
\end{equation}
For example the positive lobe contributes $\Phi(-(m-t_*)\alpha/\sqrt{A})-\Phi(-m\alpha/\sqrt A)$ and the negative lobe is exponentially smaller. The same reasoning applies to $v,B$. The three-outcome affinity is $1-s+\sqrt{s^2-c^2}$, so its deficit lies between $c^2/(2s)$ and $c^2/s$. Since $2l_c-l_s=E$ the count scales as $\Theta(\alpha e^{E\alpha^2})$.

\section{Projection and displaced counting}

\paragraph{Two coherent vectors.}
Here $\tau=g=1$. Choose the explicit, nonoptimized working point $x=b/(2D-1)$ and set $\delta=b/D$, $q=(D-1)/(D+1)$, $h_x=e^{-2x^2}$ and $R=e^{-\alpha^2}$. Measure the spectral projectors of
\begin{equation}
 M_x=\frac{i(\ket{x}\bra{-x}-\ket{-x}\bra{x})}{\sqrt{1-h_x^2}} .
\end{equation}
Its square projects onto the span of the two coherent states. Thus the spectrum is $+1,-1,0$. For real $y,z$ the coherent-state kernel is $\bra{y}T_D\ket{z}=(1-q)\exp[-(y^2+z^2)/2+qyz]$. Taking the expectation of $M_x^2$ and the absolute expectation of $M_x$ with the state in Sec.~S1 gives
\begin{align}
 s&=\frac{1-q}{1-h_x^2}\big[e^{-(1-q)(x-b)^2}+e^{-(1-q)(x+b)^2}-2h_x e^{-(1-q)b^2-(1+q)x^2}\big],\\
 c&=\frac{R(1-q)}{\sqrt{1-h_x^2}}\big[e^{-(1+q)(x-\delta)^2}-e^{-(1+q)(x+\delta)^2}\big].
\end{align}
For $\alpha=2$ and $D=11/6$ these are 0.27806352 and 0.01180769. Orient the vote to have positive expectation on the positive label. The risks at 5,393 and 5,394 copies are 0.05000784 and 0.04999211. At 6,226 copies the risk is 0.03859; at 12,000 it is 0.00707246 (Table~2 of the main text). Reversing the sign of 3\% or 4\% of nonzero outcomes independently gives 0.04834 or 0.05200, respectively.

For transmission $\gamma$ before projection keep $x$ fixed and replace $(D,b,\delta,R)$ in the kernel calculation by $(A,b_\gamma,b_\gamma/A,R_\gamma)$ with $b_\gamma=\sqrt{\eta\gamma}\alpha$ and $q=(A-1)/(A+1)$. For $\gamma=0.80$ this gives $s=0.38373586$, $c=0.00786942$ and error 0.082009 at 12,000 copies. Resetting $x$ to $b_\gamma/(2A-1)$ gives 0.082236. Neither choice presumes optimality among all projections.

\paragraph{Displacement and a detector array.}
Put the extra attenuation before the displacement. Set $b_\gamma=\alpha\sqrt{\eta\gamma}$, $h_\gamma=\gamma(D-1)/2$ and $f(z)=(1-z)/[1+h_\gamma(1-z)]$. Randomly choose either displacement $\pm iy$ with equal probabilities. The photon-number generating function for each label is a common part plus or minus a signed part, with signs exchanged on reversing the displacement. Up to orientation these parts are
\begin{align}
 P(z)&=\frac{\exp[-(b_\gamma^2+y^2)f(z)]}{1+h_\gamma(1-z)},\\
 Q(z)&=\frac{e^{-2\alpha^2+(b_\gamma^2-y^2)f(z)}\sin(2b_\gamma y f(z))}{1+h_\gamma(1-z)}.
\end{align}
To derive them, use the normally ordered form $z^{\hat n}={:}\exp[-(1-z)a^\dagger a]{:}$. Pure attenuation scales the normally ordered amplitudes by $\sqrt{\eta\gamma}$. Averaging over the remaining circular complex Gaussian displacement of variance $h_\gamma$ gives the denominator and replaces $1-z$ by $f(z)$. For a coherent dyad $\ket{u}\bra{v}$ insert $u,v^*$ in the annihilation and creation slots and multiply by $\langle v|u\rangle$. Opposite amplitudes contribute $e^{-2\alpha^2}$ and the imaginary cross term shown in $Q$.

Conditioned on $n$ photons, the probability that all land in a specified arm of an equal $M$-way splitter is $M^{-n}$. Subtract the vacuum and sum over arms. The probabilities for zero and exactly one click have common parts $P(0)$ and $M[P(1/M)-P(0)]$ and the same combinations of $Q$ for the signed parts. Multiply the zero versus one vote by the displacement sign and orient it to have a positive mean for the positive label. After averaging the signs,
\begin{equation}
 s=P(0)+M[P(1/M)-P(0)],\qquad c=|Q(0)-M[Q(1/M)-Q(0)]|.
\end{equation}
These are specific counting rules. For $N=12{,}000$, Eq.~(S29) and Sec.~S2 give errors of 6.462\% and 18.834\% at $M=3,\ y=0.46$, and 3.366\% and 14.984\% at $M=8,\ y=0.44$, for $\gamma=1$ and $0.80$, respectively (main text Table~2). A full click record also distinguishes multiplicities among the events given zero weight here.

\paragraph{A bound for adaptive displaced parity.}
For this receiver set $\tau=\gamma$, $g=1$ and omit the rotation. On each fresh copy the receiver chooses a complex displacement $\beta=(x+iy)/2$, and measures $\Pi^{(\beta)}=W(\beta)\Pi W^\dagger(\beta)$, giving $z\in\{+1,-1\}$. Both values are retained; no symmetry or fixed choice of displacement is imposed on the receiver. In our vacuum-variance-one coordinates, the expectation is $2\pi$ times the Wigner density at $(x,y)$. With $A=1+\gamma(D-1)$, $b_\gamma=\sqrt{\gamma\eta}\,\alpha$ and $R_\gamma$ as in Sec.~S1, Eq.~(S4) gives $\langle\Pi^{(\beta)}\rangle_\sigma=\mu+\sigma\Delta$ where
\begin{align*}
\mu&=\frac{1}{2A}\sum_{\ell=\pm1}\exp\!\left[-\frac{(x-2\ell b_\gamma)^2+y^2}{2A}\right],\\
\Delta&=-\frac{R_\gamma}{A}e^{-(x^2+y^2)/(2A)}\sin(2b_\gamma y/A).
\end{align*}
Here $0\leq\mu\leq 1/A$ and $|\Delta|\leq R_\gamma/A$, uniformly in $x,y$. For the binary distribution $p_\sigma(z)=(1+z\mu+\sigma z\Delta)/2$, summing the two terms in the definition of $\J$ in Sec.~S3 gives
\begin{align*}
\J&=\frac{\Delta^2}{1-\mu^2}\leq j_{\rm p}=\frac{(R_\gamma/A)^2}{1-1/A^2},\\
\max_z |G(z)/F(z)|&=\frac{|\Delta|}{1-|\mu|}\leq u_{\rm p}=\frac{R_\gamma/A}{1-1/A}.
\end{align*}
For $\alpha=2$, $D=11/6$ and $\gamma=4/5$, $A=5/3$ and $R_\gamma=e^{-112/25}<0.01134$. The last inequality follows by taking the first 20 terms of the positive Taylor series for $e^{112/25}$ and verifying their sum times $0.01134$ exceeds one. Substitution gives $j_{\rm p}<7.233503\times10^{-5}$ and $u_{\rm p}<0.01701$, so $\sqrt{1-u_{\rm p}^2}>0.9998$. In particular the one-copy affinity exceeds $h_{\rm p}=0.9999638$. Exact rational comparison gives $h_{\rm p}^{2(22937)}>0.19$ and $h_{\rm p}^{24000}>4(0.119)(1-0.119)$. The argument of Sec.~S3, which also applies to sums over binary records, now proves the necessary count of 22,938 and the strict error lower bound at 12,000 for arbitrary feedback in the displacement. This is a uniform lower bound, not an attainable error. It applies to one displaced-parity result per copy, with no further quantum gate or collective measurement. If either this measurement or the late rotation-and-homodyne measurement is chosen at each history, the conditional integral or sum is at least the smaller of their certified affinity bounds. Integrating or summing the complete history as in Sec.~S3 therefore yields the same necessary bound of 13,347 copies for this union of single-copy measurements. This union does not allow the two operations to be composed on a single copy.

\section{Calibration and readout checks}

In the early ideal setting of Table~1 a fixed angular offset multiplies the two component centers in Eqs.~(4)--(5) of the main text by $\cos\theta$. A visibility factor $V$ multiplying the off-diagonal input dyads multiplies $c$ by $V$ and leaves $s$ unchanged. We keep the sign convention fixed. At $N=12{,}000$ with the original width, separate offsets of $15^\circ$ and $20^\circ$ give errors 4.75\% and 5.18\%; separate visibilities of 0.96 and 0.95 give 4.89\% and 5.06\%. To describe symmetric errors after binning, let $p$ be the probability of erasing a nonzero vote, $u$ the probability of reversing a surviving vote, and $f$ the probability of assigning a fair random sign to a vote that was zero before erasure. With independent events across copies the resulting parameters are
\begin{equation}
 s'=(1-p)s+f(1-s),\qquad c'=(1-p)(1-2u)c.
\end{equation}
For $(p,u,f,\theta)=(0.02,0.005,0.002,5^\circ)$, the numerical error is 0.04664. For $(0.03,0.01,0.005,10^\circ)$ it is 0.05190. These examples use unit input visibility and the original width. An unknown fixed offset shared by a block requires conditioning on the offset before averaging block errors.

\paragraph{Precision of calibration.}
If $Z$ denotes the vote multiplied by the true sign, then $\E Z=c$ and $\E Z^2=s$. With $M$ independent calibration shots per placement and independent groups, the variance of the difference of means is $(2s-c_{\rm early}^2-c_{\rm late}^2)/M$ for the ideal gate. Equating twice its square root to the predicted difference and rounding up gives 224,049 per group. This is a precision calculation. A powered test at a chosen significance level would require a separate specification of the alternative and power.

\section{Independent number-basis calculation}

Define $\mathcal D[L]\rho=L\rho L^\dagger-\{L^\dagger L,\rho\}/2$. The calculation starts from the positive input vector
\begin{equation}
 c_j=e^{-\alpha^2/2}\frac{\alpha^j}{\sqrt{j!}}\frac{1+i(-1)^j}{\sqrt2}.
\end{equation}
Exponentiate $-\log(\eta)[(\bar n+1)\mathcal D[a]+\bar n\mathcal D[a^\dagger]]$ on its projector. For coherence order $\ell\geq0$, the elements $\rho_{j+\ell,j}$ form a tridiagonal system with diagonal $-(2\bar n+1)(j+\ell/2)-\bar n$ before the time multiplier. The upper entry is $(\bar n+1)\sqrt{(j+1)(j+1+\ell)}$, the lower $\bar n\sqrt{j(j+\ell)}$. Truncate at $j+\ell<M$ keeping the full outgoing rate. No renormalization is made.

For a Kerr pulse of nominal duration $T$ the integrated generator in each block has diagonal $iKT(2j+\ell)\ell/2-\kappa T(j+\ell/2)$ and upper entry $\kappa T\sqrt{(j+1)(j+1+\ell)}$. This follows from the commutator and a single lowering jump. For a pure attenuator of transmission $g$, set $KT=0$ and $\kappa T=-\log g$. The Kerr convention follows the rotating frame obtained by removing the known linear term in the Hamiltonian of Kirchmair et al.\ (main text Ref.~[18]). For strength offsets the model changes $KT$ in this corrected frame at fixed duration. It assumes that any residual linear phase is independently tracked.

Integrate the quadrature projector over $0<X\leq2.4$ by Gauss--Legendre quadrature. The number-state wavefunctions follow from $f_0=(2\pi)^{-1/4}e^{-X^2/4}$, $f_1=X f_0$ and $\sqrt{j}f_j=Xf_{j-1}-\sqrt{j-1}f_{j-2}$. Reflection multiplies $f_j$ by $(-1)^j$. The two labels are related by parity, which commutes with the channel as a conjugation. The binomial mixture in Sec.~S2 then gives the final error.

\begin{table}[!htb]
\centering\small
\caption{The same lossy Kerr pulse placed on either side of the remaining link. The pulse transmits $z=e^{-\pi\kappa/K}$, the link transmits $0.80/z$ and all rows use $\alpha=2$, $\bar n=5$, $U=2.4$ and $N=12{,}000$. Entries are numerical predictions for the fixed rule.}
\begin{tabular*}{.94\linewidth}{@{\extracolsep{\fill}}rrrrrr@{}}
\toprule
& & \multicolumn{2}{c}{Pulse first} & \multicolumn{2}{c}{Link first}\\
\cmidrule(lr){3-4}\cmidrule(lr){5-6}
$K/\kappa$ & $0.80/z$ & $s$ & Error (\%) & $s$ & Error (\%)\\
\midrule
32.5 & 0.88119 & 0.31643 & 10.010 & 0.30643 & 16.042\\
100 & 0.82553 & 0.25326 & 6.261 & 0.24675 & 15.137\\
250 & 0.81012 & 0.23029 & 5.055 & 0.22719 & 14.639\\
300 & 0.80842 & 0.22758 & 4.918 & 0.22494 & 14.575\\
400 & 0.80631 & 0.22415 & 4.746 & 0.22212 & 14.492\\
\bottomrule
\end{tabular*}
\end{table}

For instantaneous conversion, the three transmission pairs $(1,1),(1,0.8),(0.8,1)$ reproduce the Gaussian risks within $10^{-12}$. Changing the number of retained states and integration nodes from $(48,96)$ to $(72,144)$ changes the entries of the pulse and calibration scans by less than $4\times10^{-14}$. This measures numerical convergence. The finite-copy inequalities in Secs.~S2--S4 use the analytic densities independently of this truncation.

\section{Controls beyond the threshold receiver}

\paragraph{Quantum-state distinguishability.} Let $\rho_+$ and $\rho_-$ be the final density matrices for each of the two ideal gate placements at the parameters of Table~1 in the main text. With the trace norm $\|\cdot\|_1$, define the root fidelity $f_q=\|\sqrt{\rho_+}\sqrt{\rho_-}\|_1$, the overlap $q=\Tr(\sqrt{\rho_+}\sqrt{\rho_-})$, and $d_q=\|\rho_+-\rho_-\|_1/2$. For equal priors on $N$ independent copies, the optimal collective error $P_{\mathrm{coll}}$ is bounded by the Fuchs--van de Graaf inequalities \cite{supp-fvdg} and the quantum Chernoff upper bound \cite{supp-qcb}:
\begin{equation}
 \frac{1-\sqrt{1-f_q^{2N}}}{2}\le P_{\mathrm{coll}}\le \frac{q^N}{2}.
\end{equation}
Here $q$ uses the Chernoff parameter $1/2$; the bound does not require optimizing that parameter. The late unitary cannot alter these distances. The matrices are generated by the number-basis method in Sec.~S8 for the ideal gate and normalized by their computed traces for this comparison. We calculate the square roots by Hermitian diagonalization and $f_q$ by singular values. At cutoffs 48, 72 and 96, the two numerical bounds are stable to the precision in Table~S3. The inequalities hold for the exact states, but the displayed evaluations are not rigorous infinite-dimensional error enclosures.

\begin{table}[!htb]\centering\small
\caption{Numerical evaluations of the collective-measurement bounds at $N=12{,}000$, $\alpha=2$, $\bar n=5$, $\gamma=0.80$ (ideal gate). Errors in percent.}
\begin{tabular*}{.96\linewidth}{@{\extracolsep{\fill}}lrrrrr@{}}
\toprule
Placement & $d_q$ & $f_q$ & $q$ & Lower & Upper\\\midrule
Early & 0.014625 & 0.999788774 & 0.999759256 & 0.157 & 2.781\\
Late & 0.010687 & 0.999910215 & 0.999898249 & 2.987 & 14.746\\\bottomrule
\end{tabular*}
\end{table}

\paragraph{Varying the thermal transmission.} For fixed $\bar n=5$, use $D=1+2\bar n(1-\eta)$ without imposing $D=2\eta$. The densities in Sec.~S1 still apply with $m=2\sqrt{\gamma\eta}$, $r=\exp[-2\alpha^2(1-\tau\eta/d)]$ and $R_\gamma=\exp[-2\alpha^2(1-\gamma\eta/A)]$. The bounds (S13)--(S17) then retain their form. At the threshold the early fixed-rule error at $N=12{,}000$ is strictly below 5\%, and the uniform lower bound for the late rotation-and-homodyne receiver is strictly above 5\%. Both are continuous in $\eta$ (all denominators remain positive and $u<1$ near this point). Hence the strict separation persists in some open interval about $11/12$, with all other parameters and $U$ fixed. At $\eta=11/12-0.001$, the early error is 4.67\% and the late lower bound is approximately 6.40\%; at $\eta=11/12+0.001$, they are 3.80\% and 5.56\%, respectively. These two evaluations are not interval certificates for the endpoints of that neighborhood.

\paragraph{Readout after a damped pulse.} We use the same output matrices as Sec.~S8, with total transmission 0.80 and $\theta=0$. We scan $U=0.1,0.2,\ldots,7$ and refine within the neighboring grid interval around the smallest numerical error. For the continuous record we calculate the log likelihood $\ell(X)=\log[p_+(X)/p_-(X)]$ from the number-basis quadrature densities. The normal approximation to the probability that $\sum_{i=1}^N\ell(X_i)<0$ under the positive label is $\Phi(-\sqrt{N}\,\E_+\ell/\sqrt{\mathrm{Var}_+(\ell)})$. The distributions for the two labels are mirror images. Numerically integrating its mean, variance and third absolute central moment with 800 and 1200 Gauss--Legendre nodes on $[-18,18]$ (omitting densities below $10^{-22}$) gives the normal-approximation errors and Berry--Esseen terms in Table~S4, using the constant 0.4748 from Sec.~S4. The integration and Fock truncation are numerical, not certified moment bounds. The reported terms measure the scale of normal-approximation uncertainty rather than supply rigorous intervals for the infinite-dimensional model. The same computations were repeated at cutoffs 48, 72 and 96. No optimization of the quadrature angle or feedback policy is implied.

\begin{table}[!htb]\centering\small
\caption{Numerical readout controls for the damped pulse, $N=12{,}000$, $\alpha=2$, $\bar n=5$, $\gamma=0.80$. Percent errors and normal-approximation correction terms (percentage points).}
\begin{tabular*}{.96\linewidth}{@{\extracolsep{\fill}}rlrrrrr@{}}
\toprule
$K/\kappa$ & Placement & $U=2.4$ & Refined $U$ & Risk & Normal & B--E term\\\midrule
32.5 & Early & 10.010 & 2.78 & 9.219 & 7.416 & 0.739\\
32.5 & Late & 16.042 & 2.89 & 14.546 & 12.491 & 0.724\\
300 & Early & 4.918 & 2.50 & 4.873 & 3.527 & 0.911\\
300 & Late & 14.575 & 2.73 & 13.841 & 11.955 & 0.822\\\bottomrule
\end{tabular*}
\end{table}

\clearpage
\endgroup

\clearpage
\noindent Public preprint and associated materials: \url{https://doi.org/10.5281/zenodo.25453375}.
\end{document}